\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\Pbar}{\overline{P}}
\newcommand{\Y}{Y^{\vee}}
\newcommand{\Bd}{B^{\vee}}
\DeclareMathOperator{\Prym}{Prym}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\supp}{supp}
\newcommand{\Pic}{\mathrm{Pic}}

\title{An AI generated erratum to the topological Euler characteristic of a singular symplectic variety with a Prym fibration}

\author{Prompted by Claudio Fontanari}
\date{}

\begin{document}
\maketitle

\begin{abstract}
\noindent Theorem~5.4 in the nice paper by Tommaso~Matteini, \emph{A singular symplectic variety of dimension 6 with a Lagrangian Prym fibration}, manuscripta mathematica 149 (2016), 131--151, asserts that the relative compactified Prym variety $\mathcal P$ of dimension~6 attached to the K3 double cover of a generic cubic surface has topological Euler characteristic $2283$. In the present AI generated note, \textbf{Anthropic Claude Sonnet 5.5} shows that the correct value is $1599$. The original argument contained two errors: a fibre of type~(n) contributes $1$, not $3$, and the number of fibres of type~(o) is $936$, not $864$, because the curve of bitangent planes of the branch sextic has degree $96$, not $90$. As pointed out by Matteini himself in the same paper (see Remark 5.5 on p. 150), the analogous computation of the topological Euler characteristic in dimension~4 previously reported in the literature was mistaken as well. It seems like we are walking on thin ice, so we believe it is worthwhile to share this AI generated erratum. 
\end{abstract}

\section{Introduction and results}

Let $Y\subset\mathbb P^3$ be a smooth cubic surface, $Q\subset\mathbb P^3$ a quadric, $B=Y\cap Q$, $S\to Y$ the K3 double cover branched along $B$ with covering involution $\tau$, and $\mathcal P\to|\mathcal C|^\tau\cong\mathbb P^{3\vee}$ the relative compactified Prym variety of \cite{M}. The Euler characteristic is computed by integrating the Euler characteristic of the fibres over the base. Since a smooth fibre is an abelian threefold, only singular fibres contribute. \cite{M} lists the contributing types (k), (n), (o), (s) and finds weights $2,3,1,1$ and numbers $120,\,378,\,864,\,45$ of fibres, giving $120\cdot2+378\cdot3+864+45=2283$.

\begin{thm}\label{thm:main}
Assume the construction of \cite{M} (Section~\ref{sec:M}) and the genericity hypotheses (G0)--(G4) (Section~\ref{sec:hyp}). Then the fibre $\Pbar_H$ over a plane $H$ has $\chi(\Pbar_H)=0$ unless $H$ belongs to one of four finite sets of planes, with the following numbers and fibre Euler characteristics.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
type & plane section $H\cap Y$ & number of planes & $\chi(\Pbar_H)$\\
\midrule
(k) & smooth cubic, tritangent to $B$ & $120$ & $2$\\
(n) & line of $Y$ plus a conic tangent to $B$ & $27\cdot14=378$ & $1$\\
(o) & nodal cubic, bitangent to $B$ & $936$ & $1$\\
(s) & triangle of three lines of $Y$ & $45$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Consequently
\[
\chi(\mathcal P)=120\cdot2+378\cdot1+936\cdot1+45\cdot1=\mathbf{1599}.
\]
\end{thm}

\noindent\textbf{What is wrong in \cite{M}.} Two of the four contributions are miscalculated:
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item In case (n) the weight is $1$, not $3$ (Proposition~\ref{prop:n}). The paper lists three classes $\nu_*(\mathcal O(d-1)\oplus\mathcal O(-d))$, $d=0,\pm1,\pm2$, of sheaves of maximal index on a curve with disconnected normalisation. Only one of them is semistable, as the slopes of the two direct summands must agree.
\item In case (o) the number of curves is $96\cdot12-2\cdot108=936$, not $90\cdot12-2\cdot108=864$ (Propositions~\ref{prop:plucker} and \ref{prop:o}). The curve of bitangent planes of $B$ has degree $96$: the Pl\"ucker relations for the projected sextic give $b=96$, and the value $b=90$ does not satisfy them.
\end{enumerate}
The difference is $2283-1599=684=2\cdot378-72$. All other inputs of \cite{M} are unchanged: $\#(\mathrm k)=120$, $\#(\mathrm n)=378$, $\#(\mathrm s)=45$ and the weights $2$ in case (k) and $1$ in case (s).

\medskip
\noindent\textbf{What is new in the argument.} The paper computes $\chi$ of a fibre as the number of $0$-dimensional strata, in the spirit of Cook and Beauville, and uses this principle for reducible curves without proof. We replace it by a torus fixed-point argument (Section~\ref{sec:fibres}) that treats all fibres uniformly, and we classify the contributing fibres by their Prym dimension (Section~\ref{sec:classif}), instead of using the list of singular members of Theorem~5.3 of \cite{M}. The corrected degree $96$ is proved in Section~\ref{sec:counts}, together with the multiplicity $2$ needed for the count (o).

\medskip
\noindent\textbf{What is assumed.} Everything below is proved from three kinds of input: the construction and basic properties of $\mathcal P$ taken from \cite{M} (Section~\ref{sec:M}); a short list of classical facts with references (Section~\ref{sec:classical}); and the genericity hypotheses (G0)--(G4) (Section~\ref{sec:hyp}). We do not prove that these hypotheses hold for a given or for a generic pair $(Y,Q)$.

\section{Setting and hypotheses}

\subsection{Notation}
By Lemma~1.1 of \cite{M}, $S=\{x_4^2+f_2=0\}\cap\{F_3=0\}\subset\mathbb P^4$, with $Y=\{F_3=0\}\subset\mathbb P^3$, $Q=\{f_2=0\}$, $\tau:x_4\mapsto-x_4$, and $\pi:S\to Y$ the projection from $p_0=(0,0,0,0,1)$. A plane $H\subset\mathbb P^3$, i.e.\ a point of $\mathbb P^{3\vee}$, determines the curve $C_H=\pi^{-1}(H\cap Y)$, and this identifies $|\mathcal C|^\tau$ with $\mathbb P^{3\vee}$. We write $C'_H=H\cap Y$ (a plane cubic) and $C_H\to C'_H$ for the double cover $w^2=-f_2|_{C'_H}$, branched along the divisor $B\cdot H$. We say that $H$ is \emph{tangent} to $B$ if $H$ meets $B$ with multiplicity $\ge2$ at some point. $\Y\subset\mathbb P^{3\vee}$ is the dual surface of $Y$ (degree $12$), and $\Bd$ the dual surface of $B$.

\subsection{The construction of $\mathcal P$ and what we use from \cite{M}}\label{sec:M}
Let $\mathcal J=J^{\mathcal C}_{\mathcal C}$ be the relative compactified Jacobian: the moduli space of $\mathcal C$-semistable sheaves on $S$ with rank $0$, $c_1=[C]$ and $\chi=-3$. Its points are $S$-equivalence classes, represented by polystable sheaves. We write $\overline J_H=\supp^{-1}(H)$ for the fibre. For $F\in\mathcal J$ put $j(F)=\mathcal Ext^1_S(F,\mathcal O_S(-C))$ and $\eta=j\circ\tau^*$, and let $P=\mathrm{Fix}^0(\eta)$ be the connected component of $\mathrm{Fix}(\eta)$ containing the zero section (Definition~2.4 of \cite{M}). We write $\Pbar_H=P\cap\overline J_H$. We use:
\begin{enumerate}[label=(M\arabic*),leftmargin=2.6em,itemsep=2pt]
\item $P$ is closed and open in $\mathrm{Fix}(\eta)$ (it is a connected component), the map $\supp:P\to\mathbb P^{3\vee}$ is proper and surjective, $P$ is irreducible of dimension $6$ and equals the closure of its part over the smooth curves of $|\mathcal C|^\tau$, and the fibre over a smooth $C_H$ is the Prym variety $\Prym(C_H,\tau)$, an abelian threefold (Sections~2--4 of \cite{M}). The irreducibility of $P$ is implicit in the paper and is taken from it.
\item For a line bundle $L$ on $C$ and $F\in\mathcal J$ one has $j(F\otimes L)=j(F)\otimes L^{-1}$, and $j(M)=M^{-1}$ for $M$ locally free (Lemma~2.3 of \cite{M}). Hence $\eta(F\otimes L)=\eta(F)\otimes(\tau^*L)^{-1}$.
\item If $C'_H$ is smooth then $C_H$ is irreducible (last paragraph of the proof of Lemma~1.2 of \cite{M}).
\end{enumerate}

\subsection{Classical facts used}\label{sec:classical}
\begin{enumerate}[label=(F\arabic*),leftmargin=2.6em,itemsep=2pt]
\item (Pl\"ucker relations.) Let $C\subset\mathbb P^2$ be a plane curve of degree $d$ such that $C$ and its dual $C^\vee$ have only ordinary nodes and ordinary cusps as singularities (a ``generic'' curve in the sense of \cite{T}). Let $g$ be its geometric genus, $\delta,\kappa$ the numbers of nodes and cusps of $C$, and $b,f$ the numbers of bitangents and flexes of $C$ (the numbers of nodes and cusps of $C^\vee$). Then, with $d^\vee=\deg C^\vee$,
\[
d^\vee=d(d-1)-2\delta-3\kappa,\qquad g=\tfrac{(d^\vee-1)(d^\vee-2)}{2}-b-f,\qquad d=d^\vee(d^\vee-1)-2b-3f.
\]
\emph{References:} Tevelev \cite{T}, Section~1.3.C (``Correspondence of branches. Pl\"ucker formulas''): the notion of ``generic'' curve, Proposition~1.17 ($g=g^\vee$, $\kappa=f^\vee$, $\delta=b^\vee$, $b=\delta^\vee$, $f=\kappa^\vee$) and Theorem~1.18 (the four formulas above; the proof is attributed there to Griffiths--Harris \cite{GH}). (Numbering of the arXiv version.) Dedieu \cite{De}, Section~1.3: (1.10) (bitangents and flexes of $C$ give nodes and cusps of $C^\vee$; in general there are no lines with a larger tangent scheme, so nodes and cusps are the only singularities of $C^\vee$), (1.11) (Pl\"uckerian characters, in the notation $n,\check n,\beta,\iota,\delta,\kappa$), (1.12) (the relations (P1), (\v P1), (P2), (\v P2); our two relations are (P1) and (\v P1)) and (1.15) (the genus relation). Dedieu remarks at the end of Section~1.3 that the requirement that $C$ and $C^\vee$ have only nodes and cusps ``poses some delicate questions''; here it is verified directly for $B_x$ in Lemma~\ref{lem:proj}. The case needed is $C=B_x$ with $\kappa=0$.
\item The dual of a smooth surface of degree $d$ in $\mathbb P^3$ has degree $d(d-1)^2$; so $\deg\Y=12$.
\item A smooth cubic surface contains $27$ lines and has $45$ tritangent planes (planes containing three lines); a general one has no Eckardt points, i.e.\ no three concurrent lines.
\item $B=Y\cap Q$ is a canonical curve of genus $4$ in $\mathbb P^3$. A curve of genus $g$ has $2^{g-1}(2^g-1)$ odd theta-characteristics, that is $120$ for $g=4$.
\item (Compactified Jacobians of integral nodal curves.) Let $C$ be an integral nodal curve with $\delta$ nodes, $\nu:\widetilde C\to C$ its normalisation, and $T=(\mathbb C^*)^\delta\subset\Pic^0(C)$ the torus of gluing parameters.
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item $\overline J(C)$ is irreducible of dimension $g(C)$; the same holds for every partial normalisation of $C$. [Altman--Iarrobino--Kleiman \cite{AIK}, Theorem~(9); Rego \cite{R}, Theorem~A; the dimension is recalled in \cite{K}, Section~2.2.]
\item For $M\in J(C)$ (locally free) the $T$-fixed points of the closure of $T\cdot M$ are among the sheaves $\nu_*(\nu^*M(-D_I))$, where $D_I$ contains exactly one of the two preimages $p_i',p_i''$ of each node. [Oda--Seshadri \cite{OS}: Proposition~10.1 (a torsion-free sheaf of rank one that is not locally free exactly at the set $\Sigma$ of nodes is the direct image of a line bundle on the partial normalisation at $\Sigma$); Proposition~10.2 (the exact sequence $0\to H^1(\Gamma,k^*)\to\Pic(C)\to\Pic(\widetilde C)\to0$, with $H^1(\Gamma,k^*)$ the torus of gluing parameters); Theorem~10.5 and Proposition~12.17 (the $\Pic^0$-orbits in the compactified Jacobian correspond to Delone polyhedra, and orbit closures to faces); Theorem~13.2 (the normalisation of the compactification is a disjoint union of bundles $\Pic\times_T\mathrm{Temb}$ with fibre a toric variety, glued along boundary strata by translations). See also \cite{C}, Chapter~5, \cite{B}, \cite{Sa}. A direct argument: the closure of an orbit is a toric variety whose fixed points are the limits $\lim_{s\to0}\lambda(s)M$ along generic cocharacters, and writing $M=\{f\in\nu_*\nu^*M:\ f(p_i'')=g_if(p_i')\}$, the flat limit as $g_i\to0$ (resp.\ $\infty$) is the subsheaf of sections vanishing at $p_i''$ (resp.\ $p_i'$).]
\item The sheaves not locally free at the $i$-th node form a closed subset $N_i$, equal to the image of $\overline J(C_i)$ under $M\mapsto\nu_{i*}M$, where $C_i$ is the partial normalisation of $C$ at that node. [Closedness: $\dim F\otimes k(p)\ge2$ is a closed condition; the map is a bijection onto $N_i$ by \cite{OS}, Proposition~10.1, because $M=\nu_i^*F/\mathrm{torsion}$ is determined by $F$; irreducibility and dimension $g(C)-1$ follow from (i).]
\end{enumerate}
\end{enumerate}

\subsection{Genericity hypotheses}\label{sec:hyp}
For a plane $H$ with $C'=H\cap Y$, let $\widetilde C'$ be the normalisation of $C'$ and $D_H$ the pull-back to $\widetilde C'$ of the divisor $B\cdot H$ on $C'$; it has degree $6$.
\begin{enumerate}[label=(G\arabic*),leftmargin=2.6em,itemsep=3pt,start=0]
\item $Y$ is a smooth cubic surface without Eckardt points; $Q$ is a smooth quadric; $B=Y\cap Q$ is smooth, so $S$ is a smooth K3 surface. Moreover $B$ has no vanishing theta-null, and each of its $120$ odd theta-characteristics has exactly one section.
\item $B$ meets each of the $27$ lines of $Y$ transversally, in two points.
\item (\emph{Expected dimension.}) Consider the following conditions on a plane $H$, with their costs.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $C'$ is singular: cost $1$ if nodal; $2$ if cuspidal; $2$ if $C'$ is the union of a line of $Y$ and a conic; $3$ if $C'$ is a union of a line of $Y$ and a conic tangent to it (tacnode); $3$ if $C'$ is a union of three lines.
\item A singular point of $C'$ lies on $B$: cost $1$.
\item $D_H$ has multiplicity $m\ge2$ at a point of $\widetilde C'$ over a smooth point of $C'$: cost $m-1$ for each such point. If $D_H$ has multiplicity $m$ at a preimage of a singular point of $C'$ lying on $B$, the extra cost is $m-1$ for a node (each of the two preimages) and $m-2$ for a cusp.
\end{enumerate}
For every combination of these conditions, the set of planes satisfying it is empty if the total cost exceeds $3$, and finite if the total cost equals $3$.
\item (\emph{Simple ramification.}) For each line $L\subset Y$, the projection from $L$ restricted to $B$, $B\to\mathbb P^1$ (degree $4$), has only simple ramification outside $L\cap B$. The divisor $D\subset B\times B$ of Proposition~\ref{prop:108} is smooth, and the projection $D\to B$ has only simple ramification; moreover for no $p\in B$ does $T_pY$ meet $B$ at $p$ with multiplicity $\ge4$.
\item (\emph{Local transversality.}) (a) At each plane of type (o) (Proposition~\ref{prop:classif}), the curve $\Gamma_{\mathrm{bit}}$ of bitangent planes of $B$ and the surface $\Y$ are smooth and meet transversally. (b) At each plane $H=T_pY$ of type (p) (planes tangent to $Y$ at a point $p\in B$ and tangent to $B$ at a second point $q\ne p$): $p$ is not a parabolic point of $Y$; the tangent direction of $B$ at $p$ is not an asymptotic direction of $Y$; $H$ meets $B$ with multiplicity exactly $2$ at $p$ and at $q$; the sheets $\Bd_p,\Bd_q$ of $\Bd$ near $H$ (planes tangent to $B$ near $p$, resp.\ near $q$) are smooth and meet transversally along the smooth curve $\Gamma_{\mathrm{bit}}$; and $\Gamma_{\mathrm{bit}}$ meets the curve $\Gamma_p=\{T_aY:a\in B\text{ near }p\}\subset\Bd_p$ transversally inside $\Bd_p$.
\end{enumerate}
Each of (G0)--(G4) is an open condition on $(Y,Q)$ or follows from a naive parameter count. We make no claim that they hold for a given or for a generic pair; this is the only place where the result is conditional, apart from the inputs (M) and (F).

\section{The contributing planes}\label{sec:classif}

For a plane $H$ let $\nu:\widetilde C\to C=C_H$ be the normalisation, with the involution $\tilde\tau$, and let $G=\{N\in\Pic^{\underline0}(\widetilde C):\tilde\tau^*N\cong N^{-1}\}$ (line bundles of degree $0$ on every component). Let $A_H=G^0$ be its identity component, and $a_H=\dim A_H$. The Prym dimension $a_H$ governs the Euler characteristic of the fibre (Section~\ref{sec:fibres}).

\begin{lem}\label{lem:formula}
Let $C'_k$ be the irreducible components of $C'=C'_H$, $\widetilde C'_k$ their normalisations, $D_k=D_H|_{\widetilde C'_k}$ and $r_k$ the number of points of odd multiplicity of $D_k$. Then $a_H=\sum_ka_k$, where $\widetilde C'_k$ has genus $g'_k$ and:
\begin{itemize}[itemsep=1pt]
\item if $r_k>0$, the preimage of $\widetilde C'_k$ in $\widetilde C$ is a connected double cover of genus $2g'_k-1+r_k/2$ and $a_k=g'_k-1+r_k/2$;
\item if $r_k=0$ and the cover is connected (an \'etale double cover), $a_k=g'_k-1$;
\item if $r_k=0$ and the cover splits into two components exchanged by $\tilde\tau$ (this is automatic if $g'_k=0$), $a_k=g'_k$.
\end{itemize}
\end{lem}
\begin{proof}
The normalisation of $C$ over $\widetilde C'_k$ is the double cover $w^2=s$, where $\mathrm{div}(s)=D_k$, branched exactly at the odd points of $D_k$. The group $G$ is the product of the corresponding groups for the $k$'s. For a connected double cover $\widetilde C_k\to\widetilde C'_k$ the identity component is the Prym variety, of dimension $g(\widetilde C_k)-g'_k$, and Riemann--Hurwitz gives $2g(\widetilde C_k)-2=2(2g'_k-2)+r_k$. For a split cover $\widetilde C_k=C_a\sqcup C_b$ with $\tilde\tau:C_a\to C_b$, the condition $\tilde\tau^*(N_a,N_b)=(N_a^{-1},N_b^{-1})$ determines $N_b$ from $N_a$, so the group is $\Pic^0(C_a)$ of dimension $g'_k$.
\end{proof}

\begin{prop}[Classification]\label{prop:classif}
Assume (G0)--(G2). Then $a_H=0$ if and only if $H$ is of one of the following four types, and then $C_H$ is as described.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
\item[\textup{(k)}] $C'$ is smooth and $D_H=2(p_1+p_2+p_3)$ with $p_i$ distinct (a tritangent plane). Then $C$ is irreducible with three nodes (over the $p_i$), each fixed by $\tau$, and $\widetilde C\to C'$ is an \'etale double cover of an elliptic curve by an elliptic curve.
\item[\textup{(n)}] $C'=L\cup Q'$ with $L$ a line of $Y$, $Q'$ a smooth conic meeting $L$ transversally at two points off $B$, and $D_H|_{Q'}=2q+q'+q''$ with $q,q',q''$ distinct and off $L$. Then $C=C_1\cup C_2$, with $C_1\cong\mathbb P^1$ over $L$ and $C_2$ a rational curve with one node (over $q$) over $Q'$, and $C_1\cap C_2$ consists of $4$ points.
\item[\textup{(o)}] $C'$ is nodal irreducible with node off $B$, and $D_H=2q_1+2q_2+q_3+q_4$ with distinct points. Then $C$ is irreducible, rational, with four nodes: two fixed by $\tau$ (over $q_1,q_2$) and two exchanged by $\tau$ (over the node of $C'$).
\item[\textup{(s)}] $C'$ is a triangle of three lines of $Y$ with vertices off $B$. Then $C=C_1\cup C_2\cup C_3$ with $C_i\cong\mathbb P^1$ and $C_i\cap C_j$ two points exchanged by $\tau$.
\end{enumerate}
\end{prop}

\begin{proof}
A line $\ell\subset Y$ meets $B$ transversally in $2$ points by (G1), so $D_\ell$ has two simple points: $r=2$, $g'=0$, $a_\ell=0$ for every line component. We go through the possible types of $C'$ (a plane section of a smooth cubic surface is reduced, and its singularities are as listed in (G2)(a)).

\emph{(I) $C'$ smooth.} Then $g'=1$ and $a=r/2$ if the cover is connected, which holds by (M3). So $a=0$ iff $r=0$, i.e.\ all multiplicities of $D_H$ are even: patterns $(2,2,2),(4,2),(6)$, of costs $3,4,5$. By (G2) only $(2,2,2)$ occurs; this is (k).

\emph{(II) $C'$ irreducible singular.} Then $g'=0$, $\widetilde C'=\mathbb P^1$ and $a=-1+r/2$ for $r>0$, $a=0$ for $r=0$, so $a=0$ iff $r\le2$. Let $z$ be the singular point.
\begin{itemize}[itemsep=1pt]
\item $z\notin B$: $D_H$ is a divisor of degree $6$ on $\mathbb P^1$ with at most two odd points. The patterns are $(1,1,2,2)$, $(1,1,4)$, $(1,3,2)$, $(3,3)$, $(1,5)$ and the all-even ones $(2,2,2),(4,2),(6)$, with costs, for a nodal $C'$ ($1$ plus the contact costs), $3,4,4,5,5$ and $4,5,6$. For a cuspidal $C'$ the base cost is $2$, so all cost $>3$. By (G2) only the nodal $(1,1,2,2)$ occurs; this is (o).
\item $z\in B$: extra cost $1$ for (b). For a node, the preimages $z',z''$ have multiplicities $m',m''\ge1$. If both are odd, then $r\ge2$ and the remaining points must be even: $(2,2)$ or $(4)$ outside, at least $2$ more in cost, total $\ge4$. If one of $m',m''$ is even $\ge2$ the cost is $\ge1+1+1$ and the remaining degree $6-m'-m''$ forces an additional contact, total $\ge4$. For a cusp, $m\ge2$ and the base cost is $2+1=3$; any additional contact brings the cost above $3$, and with none the pattern has $r=4$. All excluded by (G2).
\end{itemize}

\emph{(III) $C'=L\cup Q'$, line plus conic} (base cost $2$). Then $a=a_Q$, and $a_Q=g'-1+r_Q/2$ with $g'=0$. Now $D_Q$ has degree $4$. If $r_Q=4$ ($D_Q=(1,1,1,1)$) then $a=1$. If $r_Q\le2$ then $a_Q=0$ (for $r_Q=0$ the cover splits). The patterns with $r_Q\le2$ are $(2,1,1)$ (cost $2+1=3$), $(3,1)$, $(2,2)$, $(4)$ (costs $\ge4$). By (G2) only $(2,1,1)$ occurs. Moreover the conditions ``$L$ is tangent to $Q'$'' (tacnode, a finite set of planes, cost $3$) and ``$L\cap Q'$ meets $B$'' (cost (b)) bring the cost above $3$ when combined with a tangency, hence do not occur. This is (n).

\emph{(IV) $C'$ a union of three lines}: $a=0$ always; this is (s), and the vertices are off $B$ because otherwise cost (b) is added to the base cost $3$. Since $Y$ has no Eckardt point the lines are not concurrent.

The descriptions of $C$ follow from the double cover $w^2=-f_2$: for (k), $C'$ is smooth and tangent to $B$ at $p_1,p_2,p_3$; for (n), the normalisation of $C$ over $Q'$ is a double cover of $\mathbb P^1$ branched at the two odd points $q',q''$ and the point $q$ gives a node; for (o), the nodes of $C$ lie over $q_1,q_2$ (fixed by $\tau$) and over the node of $C'$ (two preimages, exchanged); for (s), each $C_i$ is a double cover of a line branched at two points. In all cases the arithmetic genus is $4$: $g(\widetilde C)+\delta-(\#\text{components}-1)=1+3-0$ for (k); $0+5-1$ for (n); $0+4-0$ for (o); $0+6-2$ for (s).
\end{proof}

\section{Euler characteristics of the fibres}\label{sec:fibres}

\subsection{Preliminaries}

\begin{lem}[Torus fixed points]\label{lem:torus}
If a torus $T$ acts algebraically on a complex variety $X$, then $\chi(X)=\chi(X^T)$.
\end{lem}
\begin{proof}
$X\setminus X^T$ is a finite union of locally closed pieces fibred over varieties with fibre $T/\mathrm{Stab}$, a positive-dimensional torus with $\chi=0$.
\end{proof}

For a curve $C=C_H$ let $H^0_C\subset\Pic^{\underline 0}(C)$ be the identity component of $\{L:\tau^*L\cong L^{-1}\}$.

\begin{prop}[Stability]\label{prop:stable}
The group $H^0_C$ acts on $\overline J_H$ by tensor product, commutes with $\eta$, and preserves $\Pbar_H$.
\end{prop}
\begin{proof}
Tensoring by a line bundle of degree $0$ on every component preserves $\mathcal C$-semistability, hence acts on $S$-equivalence classes. By (M2), $\eta(F\otimes L)=\eta(F)\otimes(\tau^*L)^{-1}=\eta(F)\otimes L$ for $L\in H^0_C$. So $H^0_C$ acts on $\mathrm{Fix}(\eta)\cap\overline J_H$. By (M1), $\Pbar_H$ is open and closed in it. For $y\in\Pbar_H$ the orbit $H^0_C\cdot y$ is connected, contained in $\mathrm{Fix}(\eta)\cap\overline J_H$ and contains $y$; so it lies in $\Pbar_H$.
\end{proof}

\begin{lem}[Stabilisers]\label{lem:stab}
Let $F$ be a torsion-free sheaf of rank one on every component of a reduced curve $C$, $\widetilde F:=\nu^*F/\mathrm{torsion}$, a line bundle on the normalisation, and $L\in\Pic^{\underline0}(C)$. If $F\otimes L\cong F$ then $\nu^*L$ is trivial. If $C$ is nodal and $F=\bar\nu_*M$ for $\bar\nu:\overline D\to C$ the partial normalisation at the set $\Sigma$ of nodes where $F$ is not locally free and $M$ a line bundle on $\overline D$, then $F\otimes L\cong F$ iff $\bar\nu^*L$ is trivial.
\end{lem}
\begin{proof}
$(F\otimes L)^\sim=\widetilde F\otimes\nu^*L$, so an isomorphism $F\otimes L\cong F$ gives $\widetilde F\otimes\nu^*L\cong\widetilde F$, hence $\nu^*L\cong\mathcal O$ on every component. For the second claim, $F\otimes L=\bar\nu_*(M\otimes\bar\nu^*L)$ and $M=\bar\nu^*F/\mathrm{torsion}$ is determined by $F$.
\end{proof}

\begin{lem}[Rational case]\label{lem:graph}
Let $C$ be a nodal curve all of whose components have rational normalisation, with dual graph $\Gamma$ ($\tau$ acts on $\Gamma$). Then $\Pic^{\underline0}(C)=\mathrm{Hom}(H_1(\Gamma),\mathbb C^*)$ and $H^0_C=\mathrm{Hom}(H_1(\Gamma)/\mathrm{sat}(1+\tau)H_1(\Gamma),\mathbb C^*)$ is a torus. For $F=\bar\nu_*M$ as in Lemma~\ref{lem:stab}, $F$ is fixed by $H^0_C$ if and only if $H_1(\Gamma_{\overline D};\mathbb Q)\subset H_1(\Gamma;\mathbb Q)^\tau$, where $\Gamma_{\overline D}$ is $\Gamma$ with the edges of $\Sigma$ removed. A polystable sheaf $\bigoplus F_k$ is fixed if and only if each $F_k$ is.
\end{lem}
\begin{proof}
The first two claims are the description of $\Pic^0$ of a nodal curve with rational components as a torus of gluing parameters (\cite{OS}, Proposition~10.2), and $L\in H^0_C$ means $L\circ(1+\tau)=1$ on $H_1$, connected component. By Lemma~\ref{lem:stab}, $F$ is fixed iff all $L\in H^0_C$ vanish on $H_1(\Gamma_{\overline D})$, i.e.\ iff the image of $H_1(\Gamma_{\overline D})$ in the free quotient $H_1/\mathrm{sat}(1+\tau)H_1\cong H_1^-$ is zero, i.e.\ $H_1(\Gamma_{\overline D};\mathbb Q)\subset H_1^+$. A connected group preserves the finite set of isomorphism classes of the summands of a polystable sheaf, hence fixes each of them.
\end{proof}

\begin{lem}[No stable sheaf from a tree]\label{lem:tree}
Let $F=\bar\nu_*M$ be a torsion-free sheaf of rank one on a nodal curve $C_I$ (a union of $V\ge2$ components $C_i$ with smooth rational normalisation), where the partial normalisation $\overline D$ has a tree as dual graph, and let $\mu=\chi(F)/(C_I\cdot C)$. If $\mu\,(C_i\cdot C)\in\mathbb Z$ for every $i$, then $F$ is not stable.
\end{lem}
\begin{proof}
Let $G_i\subset F$ be the subsheaf of sections supported on $C_i$ (proper, since $V\ge2$). If $d_i=\deg M|_{C_i}$ and $k_i$ is the valency of the vertex $i$ in the tree, then $\chi(G_i)=d_i+1-k_i$, and $\chi(F)=\sum_i(d_i+1)-E$ with $E=V-1$ edges. Hence $\sum_i\chi(G_i)=\chi(F)-E$. Stability gives $\chi(G_i)<\mu\,(C_i\cdot C)$, an integer, so $\chi(G_i)\le\mu\,(C_i\cdot C)-1$. Summing, $\chi(F)-E\le\chi(F)-V$, i.e.\ $V\le E=V-1$, a contradiction.
\end{proof}

\subsection{Vanishing when the Prym has positive dimension}

\begin{prop}\label{prop:vanish}
If $a_H>0$ then $\chi(\Pbar_H)=0$.
\end{prop}
\begin{proof}
Let $\rho:H^0_C\to\Pic^{\underline0}(\widetilde C)$ be $\nu^*$. Its image lies in $G$.

\emph{$\rho(H^0_C)=A_H$.} The map $\nu^*:\Pic^{\underline0}(C)\to\Pic^{\underline0}(\widetilde C)$ is surjective with connected commutative affine kernel $K$ (for nodal $C$ this is \cite{OS}, Proposition~10.2; for arbitrary reduced singularities it is the standard description of $\Pic^0$ of a singular curve as an extension of $\Pic^0$ of the normalisation by a connected commutative affine group, see Serre \cite{Se}, Chapters~IV and~V). Let $\{L:\tau^*L\cong L^{-1}\}\to G$ be the induced map. Given $N\in G$, choose $L_0$ with $\nu^*L_0=N$; then $u=L_0\otimes\tau^*L_0\in K^\tau$, and $N$ lies in the image iff $u\in(1+\tau)K$. In characteristic $0$, $(1+\tau)K=(K^\tau)^0$ for $K$ a product of a torus and a vector group, so the cokernel injects into the finite group $\pi_0(K^\tau)$. Hence $\rho(H^0_C)$ has finite index in $G$, and equals $G^0=A_H$.

\emph{Orbits.} Let $[F]\in\Pbar_H$, with polystable representative $F=\bigoplus F_k$. By Lemma~\ref{lem:stab} applied to each $F_k$ on its support, the identity component of the stabiliser of $[F]$ lies in $\ker\rho$. So the orbit $H^0_C\cdot[F]$ fibres over $A_H/(\text{finite})$, an abelian variety of positive dimension, and has $\chi=0$. By Proposition~\ref{prop:stable}, $H^0_C$ acts on $\Pbar_H$, and by Rosenlicht's theorem $\Pbar_H$ is a finite union of locally closed invariant pieces whose points are separated by orbits; integrating $\chi$ over the orbit space gives $\chi(\Pbar_H)=0$.
\end{proof}

\subsection{The contributing fibres}

\begin{prop}[Case (s)]\label{prop:s}
For $H$ of type (s), $\chi(\Pbar_H)=1$.
\end{prop}
\begin{proof}
All components have rational normalisation, so Lemma~\ref{lem:graph} applies. Here $\Gamma$ has vertices $1,2,3$ and edges $e_{ij},e'_{ij}$ ($i<j$) exchanged by $\tau$. The invariant part $H_1(\Gamma;\mathbb Q)^\tau$ is the line spanned by $t+\tau t$, $t=e_{12}+e_{23}-e_{13}$, which has support on all $6$ edges; a subgraph whose cycle space lies in this line has no cycle, because the only subgraph containing the support of $t+\tau t$ is $\Gamma$, whose cycle space has dimension $4$. So $F=\bar\nu_*M$ is fixed iff $\Gamma_{\overline D}$ is a forest. The slope is $\mu=-1/2$ and $\mu\,(C_i\cdot C)=-1\in\mathbb Z$.

A polystable $F=\bigoplus F_k$ with supports $C_{I_k}$ ($I_k$ a partition of $\{1,2,3\}$) has $\chi(F_k)=-|I_k|$. If $|I_k|=1$, $F_k=\mathcal O_{C_i}(-2)$. If $|I_k|\ge2$, $F_k$ is stable; if it is fixed then $\Gamma_{\overline D}$ is a forest, connected (else $F_k$ is decomposable), hence a tree, and Lemma~\ref{lem:tree} (the numbers $\mu(C_i\cdot C)=-1$ are integers) says $F_k$ is not stable. So the only fixed polystable class is $\mathcal O_{C_1}(-2)\oplus\mathcal O_{C_2}(-2)\oplus\mathcal O_{C_3}(-2)$.

$\Pbar_H$ is projective, non-empty (by (M1)) and $H^0_C$ is a torus acting on it (Proposition~\ref{prop:stable}), so by Borel's fixed point theorem $\Pbar_H^{H^0_C}\ne\emptyset$. Since the fixed locus in $\overline J_H$ is a single point, $\Pbar_H^{H^0_C}$ is that point, and Lemma~\ref{lem:torus} gives $\chi(\Pbar_H)=1$.
\end{proof}

\begin{prop}[Case (n)]\label{prop:n}
For $H$ of type (n), $\chi(\Pbar_H)=1$. The only $H^0_C$-fixed point of $\overline J_H$ is $\mathcal O_{C_1}(-2)\oplus\nu_*\mathcal O_{\mathbb P^1}(-3)$ ($\nu:\widetilde C_2\to C_2$ the normalisation).
\end{prop}
\begin{proof}
$C_1\cdot C=2$, $C_2\cdot C=4$, $C_1\cdot C_2=4$, $\mu=-1/2$. The graph $\Gamma$ has vertices $v_1,v_2$, four edges $e_1,e_1',e_2,e_2'$ between them (with $\tau:e_i\leftrightarrow e_i'$) and a loop $\ell$ at $v_2$ (the node of $C_2$, whose two branches are exchanged by $\tau$, so $\tau\ell=-\ell$). Then $H_1(\Gamma;\mathbb Q)^\tau=\mathbb Q\,(e_1+e_1'-e_2-e_2')$. A subgraph whose cycle space lies in this line contains no cycle: two edges between $v_1,v_2$ form a cycle not in the line, and so does $\ell$, while the line itself requires all four edges and then the cycle space has dimension $3$. So $F$ is fixed iff $\Gamma_{\overline D}$ is a forest.

A polystable $F$ is either stable on $C$ or $F_1\oplus F_2$ with $F_i$ supported on $C_i$ and $\chi(F_1)=-1$, $\chi(F_2)=-2$ (equal slopes $-1/2$). If $F$ is stable and fixed, $\overline D$ is a tree with $V=2$ and $\mu(C_i\cdot C)\in\{-1,-2\}\subset\mathbb Z$, contradicting Lemma~\ref{lem:tree}. If $F=F_1\oplus F_2$: $F_1=\mathcal O_{C_1}(-2)$; $F_2$ is a torsion-free sheaf on the rational nodal curve $C_2$, fixed iff $\ell$ is removed, i.e.\ $F_2=\nu_*L_2$ with $L_2$ a line bundle on $\mathbb P^1$ of $\chi=-2$, i.e.\ $L_2=\mathcal O(-3)$. The conclusion follows as in Proposition~\ref{prop:s}.
\end{proof}

\begin{prop}[Case (o)]\label{prop:oweight}
For $H$ of type (o), $\chi(\Pbar_H)=1$.
\end{prop}
\begin{proof}
$C$ is irreducible, so every torsion-free sheaf of rank one is stable and $\overline J_H=\overline J(C)$. $\Gamma$ has one vertex and four loops $\ell_1,\dots,\ell_4$ with $\tau\ell_1=-\ell_1$, $\tau\ell_2=-\ell_2$ (the nodes over $q_1,q_2$ are fixed with branches exchanged) and $\tau$ exchanging $\ell_3,\ell_4$ up to sign. Then $H_1^\tau=\mathbb Q(\ell_3+\tau\ell_3)$. A subgraph with a non-empty set of loops $R$ has cycle space spanned by $R$, which is never contained in $H_1^\tau$ (a single $\ell_3$ is not invariant, nor is any set containing $\ell_1,\ell_2$ or both $\ell_3,\ell_4$). So $F=\bar\nu_*M$ is fixed iff $R=\emptyset$, i.e.\ $\Sigma$ is all four nodes and $F=\nu_*L$, $L\in\Pic^{-4}(\mathbb P^1)$: a single point. The conclusion follows as in Proposition~\ref{prop:s}.
\end{proof}

\begin{prop}[Case (k)]\label{prop:k}
For $H$ of type (k), $\chi(\Pbar_H)=2$.
\end{prop}
\begin{proof}
Here $\widetilde C$ is elliptic, $C'=C/\tau$ is a smooth plane cubic, and $\pi:\widetilde C\to C'$ is an \'etale double cover, i.e.\ $\tau$ is translation by a $2$-torsion point $q=[p_i'-p_i'']$ (the same for $i=1,2,3$). Put $E=\Pic^{-3}(\widetilde C)$, embedded in $\overline J(C)$ by $L\mapsto\nu_*L$, and $T=(\mathbb C^*)^3\subset\Pic^0(C)$ the torus of gluing parameters.

\emph{Step 1: which group.} For a smooth $C_t$ and $M$ locally free with $\eta(M)=M$ we have $M\otimes\tau^*M\cong\mathcal O$ by (M2), i.e.\ $\pi^*\Nm(M)\cong\mathcal O$; the cover is ramified, so $\pi^*$ is injective and the fibre $P_t$ equals $\ker\Nm$. On $C$, the group $\ker\Nm\subset\Pic^0(\widetilde C)$ has order $2$, namely $\{0,q\}$, being the kernel of the dual isogeny of $\pi^*$. (This is the relevant ``Prym'' here: the connected component $\mathrm{Fix}^0(-\tau^*)$ of Definition~2.1 of \cite{M} read literally is a point.)

\emph{Step 2: reduction to counting.} $\tau$ inverts each gluing parameter, so $T\subset H^0_C$, and $H^0_C=T$ since $\tau$ acts trivially on $\Pic^0(\widetilde C)$ and so the elliptic part contributes only $E[2]$. By Proposition~\ref{prop:stable}, $T$ acts on $\Pbar_H$. By Lemma~\ref{lem:stab} the $T$-fixed points of $\overline J(C)$ are the sheaves with $\Sigma$ equal to all nodes, i.e.\ the points of $E$ (here: a $T$-fixed $F=\bar\nu_*M$ must have $\bar\nu^*L$ trivial for all $L\in T$, and $L|_{\overline D}$ is nontrivial for $T$ if $\overline D$ keeps a node). By Lemma~\ref{lem:torus}, $\chi(\Pbar_H)=\#(\Pbar_H\cap E)$.

\emph{Step 3: at least two points.} The orbit $T\cdot\mathcal O_C$ is connected, lies in $\mathrm{Fix}(\eta)\cap\overline J_H$ (since $\eta$ commutes with $T$ and fixes $\mathcal O_C$) and contains $\mathcal O_C\in P$, so lies in $\Pbar_H$ (Proposition~\ref{prop:stable}), and so does its closure. By (F5)(ii), the closure contains the sheaves $\nu_*\mathcal O(-D_I)$, $I\subset\{1,2,3\}$. Exchanging $p_i'$ and $p_i''$ changes the class by $q$, so these classes form exactly two points of $E$.

\emph{Step 4: at most two points.} Let $x=\nu_*L\in\Pbar_H\cap E$ and $Z$ an irreducible component of $\Pbar_H$ through $x$.
\begin{enumerate}[label=(\alph*),itemsep=2pt]
\item $3\le\dim Z\le4$. Indeed $\Pbar_H$ is the fibre over $H$ of $\supp:P\to\mathbb P^{3\vee}$, a morphism of irreducible varieties of dimensions $6$ and $3$ (M1), so each component has dimension $\ge3$; and $\Pbar_H\subset\overline J(C)$, of dimension $4$ by (F5)(i).
\item $Z$ is $T$-invariant, because $T$ acts on $\Pbar_H$ (Proposition~\ref{prop:stable}) and a connected group preserves each irreducible component.
\item $E\not\subset Z$: $\eta$ acts on $E$ by $L\mapsto\tau^*L^{-1}(\text{a fixed divisor})$, with differential $-1$, hence has only finitely many fixed points on $E$ (the four solutions of $2p=q$), and $\Pbar_H\subset\mathrm{Fix}(\eta)$.
\item $\dim Z=3$ and $Z$ contains a locally free sheaf. If $\dim Z=4$ then $Z=\overline J(C)\supset E$ by (F5)(i), contradicting (c). If $Z\subset N_i$ for some $i$ then $Z=N_i$ (irreducible of dimension $3$, (F5)(iii)), and $N_i\supset E$, again contradicting (c). So $Z\not\subset N_1\cup N_2\cup N_3$, as $Z$ is irreducible; hence there is $M\in Z$ locally free.
\item $x$ is a vertex. $T\cdot M\subset Z$ by (b), has dimension $3$ because $T$ acts freely on locally free sheaves (Lemma~\ref{lem:stab}), so $Z=\overline{T\cdot M}$. By (F5)(ii), the $T$-fixed points of $Z$ are among the sheaves $\nu_*(\nu^*M(-D_I))$. As $x\in Z$ is $T$-fixed, $L=\nu^*M(-D_I)$ for some $I$. (The eight sheaves $\nu_*(\nu^*M(-D_I))$ are the vertices of the cube-shaped Delone cell, i.e.\ of the toric variety normalising $Z$; they need not be distinct in $J(C)$. Here they collapse to at most two points of $E$, see Step~3, because $[p_i'-p_i'']=q$ for $i=1,2,3$. This is consistent with $\chi(P^H)=2$: the gluing of the boundary strata of the compactified Jacobian identifies the vertices, so no contradiction arises with the fact that a complete toric threefold has at least four fixed points.)
\item The norm. The locus $\{\Nm(M)=\mathcal O\}$ is closed in the locally free locus of $\mathcal J$ over a neighbourhood $U$ of $H$ in $\mathbb P^{3\vee}$ over which $C'_{H'}$ is smooth, so that $\mathrm{Pic}^0$ of the cubics is an abelian scheme and its zero section is closed (the norm exists for the finite flat double cover of families of curves), and contains $P_t$ for smooth $C_t$ (Step~1). By (M1), $P$ is the closure of its part over the smooth curves (this is a local statement over $U$), so the locus contains $P\cap J^{\mathrm{lf}}$, and $\Nm_{C/C'}(M)=\mathcal O_{C'}$. The length-one cokernels of $\pi_{C*}M\to\pi_*\nu^*M$ and of $\pi_{C*}\mathcal O_C\to\pi_*\mathcal O_{\widetilde C}$ cancel in the ratio defining the norm, so $\Nm_{\widetilde C/C'}(\nu^*M)=\mathcal O$. Since $\Nm(D_I)=\sum_i\pi(p_i)$ does not depend on $I$, $\Nm(L)=\mathcal O(-\sum_i\pi(p_i))$. So $L$ lies in a coset of $\ker\Nm=\{0,q\}$, which has two elements.
\end{enumerate}
Hence $\Pbar_H\cap E$ has exactly two points, and $\chi(\Pbar_H)=2$.
\end{proof}

\section{Counting the contributing planes}\label{sec:counts}

\begin{prop}\label{prop:easy}
Under (G0)--(G3): $\#(\mathrm k)=120$, $\#(\mathrm s)=45$ and $\#(\mathrm n)=27\cdot14=378$.
\end{prop}
\begin{proof}
(k) A tritangent plane has $H\cdot B=2(p_1+p_2+p_3)$, and $B\subset\mathbb P^3$ is canonical, so $2D\sim K_B$ with $D=p_1+p_2+p_3$: $D$ is an effective theta-characteristic. By (G0), the effective theta-characteristics of degree $3$ are exactly the $120$ odd ones, each with a unique effective divisor, and distinct divisors give distinct planes. By (G2) the section $C'$ of such a plane is smooth (a singular $C'$ would add cost). So there are $120$ planes. (s) By (F3), $45$ planes, vertices off $B$ by (G2). (n) Fix a line $L\subset Y$ and project from $L$: $B\to\mathbb P^1$ has degree $6-2=4$ by (G1). A plane through $L$ is tangent to $B$ at a point $q\notin L$ iff $q$ is a ramification point; at the two points of $L\cap B$ the map is unramified since $T_pB\ne L$. By (G3) the ramification is simple, and Riemann--Hurwitz gives $2\cdot4-2=6=4\cdot(-2)+R$, so $R=14$. Each ramification point gives a plane of type (n) by (G2), and distinct points give distinct planes (a plane of two tangencies would cost more than $3$). A plane contains at most one line in the type (n) (the other components are a conic), so the $27$ pencils give $27\cdot14$ distinct planes.
\end{proof}

\begin{lem}[General projection]\label{lem:proj}
Assume (G0) and (G2). For a general point $x\in\mathbb P^3$, the plane sextic $B_x$ (projection of $B$ from $x$) has exactly $\delta=6$ nodes, all ordinary, and no other singularities, and its dual curve $B_x^\vee$ has only ordinary nodes and ordinary cusps. In particular (F1) applies to $B_x$ with $\kappa=0$.
\end{lem}
\begin{proof}
\emph{The curve $B_x$.} Let $x\notin Q$ and $\ell$ a line through $x$. Then $\ell$ meets $Q$ in at most two points counted with multiplicity, hence meets $B\subset Q$ in at most two points counted with multiplicity. So $\ell$ is a secant meeting $B$ transversally in two points, or a tangent meeting $B$ only at the point of tangency, or meets $B$ once. The tangent lines of $B$ sweep out a surface, so a general $x$ lies on none of them, and $B_x$ has no cusps. For the two branches of a node of $B_x$ to be tangent one needs $x$ in the plane spanned by the secant and the tangent lines at its two points; as $B$ is not planar the pairs $(q_1,q_2)$ with this property form a curve in $B\times B$, and the corresponding secants sweep out a surface, avoided by a general $x$. The number of nodes is $10-4=6$.

\emph{The dual curve.} Since no tangent line of $B$ passes through $x$, the projection $\pi_x|_B$ is an immersion. A line $\ell$ of the target plane is $\pi_x(H)$ for the plane $H\ni x$ spanned by $x$ and $\ell$, and the intersection multiplicity of $\ell$ with the branch of $B_x$ through $\pi_x(q)$ is the contact order of $H$ with $B$ at $q$. So the tangent scheme of $\ell$ with $B_x$ is read off the contact pattern of $H$ with $B$ (at a node, with the two contact orders at the two preimages). By (G2), the planes with contact pattern $(4)$, $(3,2)$ or $(2,2,2)$ form a finite set, and those with worse patterns ($(3,3)$, $(5)$, $\dots$) do not exist. A general $x$ does not lie on any plane of this finite set, so no line of the target plane has a larger tangent scheme than: one point of multiplicity $2$ (smooth point of the dual), one point of multiplicity $3$ (a flex), or two points of multiplicity $2$ (a bitangent). By \cite{T}, Section~1.3.C, and \cite{De}, (1.10), bitangents give ordinary nodes and flexes give cusps of $B_x^\vee$, and there are no other singularities. Thus $B_x$ and $B_x^\vee$ have only nodes and cusps, as required in (F1).
\end{proof}

\begin{prop}[Degree of the bitangent curve]\label{prop:plucker}
The curve $\Gamma_{\mathrm{bit}}\subset\mathbb P^{3\vee}$, the closure of the planes tangent to $B$ at two distinct points, has degree $96$.
\end{prop}
\begin{proof}
The degree is the number of such planes through a general point $x$, i.e.\ the number of bitangents $b$ of the projection $B_x$. By Lemma~\ref{lem:proj}, $B_x$ is a plane sextic with $\delta=10-4=6$ nodes and no cusps, of genus $4$, and (F1) applies. Its class is $d^*=d(d-1)-2\delta=30-12=18$. The Pl\"ucker relations
\[
g=\tfrac{(d^*-1)(d^*-2)}{2}-b-f,\qquad d=d^*(d^*-1)-2b-3f
\]
become $b+f=136-4=132$ and $2b+3f=306-6=300$, so $f=36$ and $b=96$. The value $f=36$ agrees with $3d(d-2)-6\delta=72-36$. The value $b=90$ of \cite{M} does not satisfy these relations. Independent check by the de Jonqui\`eres formula for divisors $2p_1+2p_2+p_3+p_4$ in the $g^2_6$ of planes through $x$: the coefficient of $t_1t_2t_3t_4$ in $(1+4t_1+4t_2+t_3+t_4)^4$ is $4!\cdot4^2=384$; dividing by $2!\,2!$ gives $96$.
\end{proof}

\begin{prop}[The number of planes of type (p)]\label{prop:108}
Let $\Delta\subset B\times B$ be the diagonal, $f_1=B\times\{\mathrm{pt}\}$, $f_2=\{\mathrm{pt}\}\times B$, and $D\subset B\times B$ the residual of $2\Delta$ in the divisor of $\sum_ix_i\partial_iF_3(p)$ on $B\times B$ (with $x$ in the first factor, $p$ in the second). Then $\#(\mathrm p)=108$, the number of planes $T_pY$, $p\in B$, tangent to $B$ at a second point.
\end{prop}
\begin{proof}
The equation has bidegree $(1,2)$, so its divisor is $\sim6f_2+12f_1$; it vanishes to order $2$ along $\Delta$ (for $x=p+\varepsilon$ with $\varepsilon\in T_pB\subset T_pY$ it vanishes to second order), so $D\sim12f_1+6f_2-2\Delta$. Numerically $f_1f_2=1$, $f_i^2=0$, $\Delta f_i=1$ and $\Delta^2=2-2g(B)=-6$. [In \cite{M} the products with the diagonal are printed as $0$; the value $K_D\cdot D=132$ requires $\Delta\cdot f_i=1$.] With $K_{B\times B}\sim6f_1+6f_2$ and adjunction, $K_D\cdot D=(18f_1+12f_2-2\Delta)(12f_1+6f_2-2\Delta)=252-96-24=132$. $D$ is smooth by (G3), so $2g(D)-2=132$, and Riemann--Hurwitz for $D\to B$ of degree $4$ gives $132=4\cdot6+R$, $R=108$. The ramification points $(p,q)$ with $q\ne p$ are exactly the planes $T_pY$ tangent to $B$ at $q$. At the points of $D\cap\Delta$ the map $D\to B$ is unramified: writing the contact function of $T_pY$ with $B$ as $(t-s)^2\psi(s,t)$, $D=\{\psi=0\}$ and ramification at the diagonal would need contact $\ge4$, excluded by (G3). So $\#(\mathrm p)=R=108$.
\end{proof}

\begin{prop}[Multiplicity at planes of type (p)]\label{prop:mult}
At a plane $H$ of type (p), the intersection multiplicity of $\Gamma_{\mathrm{bit}}$ and $\Y$ is $2$.
\end{prop}
\begin{proof}
Near $H=T_pY$, $\Gamma_{\mathrm{bit}}=\Bd_p\cap\Bd_q$ by (G4)(b). For $a\in B$ near $p$ choose affine coordinates $(x_s,x_r,z)$ at $b(a)$, with $T_{b(a)}Y=\{z=0\}$ and the tangent line $\ell_a$ of $B$ equal to the $x_s$-axis, so that $Y=\{z=\eta_a(x_s,x_r)\}$ with $\eta_a=\tfrac12(h_{11}x_s^2+2h_{12}x_sx_r+h_{22}x_r^2)+O(3)$ and Hessian $(h_{ij}(a))$ invertible, since $p$ is not parabolic (G4)(b); also $h_{11}(a)\ne0$ since the direction of $B$ is not asymptotic. The planes tangent to $B$ at $b(a)$ are $H_{a,\lambda}:\ z=\lambda x_r$, and $(a,\lambda)\mapsto H_{a,\lambda}$ parametrises $\Bd_p$ near $H$ as an immersion, because $H$ meets $B$ with multiplicity exactly $2$ at $p$. $H_{a,\lambda}$ is tangent to $Y$ near $b(a)$ iff $\eta_a-\lambda x_r$ has a critical point with critical value $0$. For small $\lambda$ it has a unique nondegenerate critical point $x=\lambda\,\mathrm{Hess}^{-1}(0,1)^T+O(\lambda^2)$ and critical value
\[
\Phi(a,\lambda)=\tfrac12\lambda^2(\mathrm{Hess}^{-1})_{rr}-\lambda x_r+O(\lambda^3)=-\tfrac12\lambda^2(\mathrm{Hess}^{-1})_{rr}+O(\lambda^3)=-\frac{h_{11}(a)}{2\det\mathrm{Hess}(a)}\,\lambda^2+O(\lambda^3).
\]
The same critical value $F(H')$ is defined for every plane $H'$ near $H$ and is a local defining function of $\Y$ with $dF\ne0$ ($\Y$ is smooth at non-parabolic points). Thus $F|_{\Bd_p}=\lambda^2u$ with $u(a,0)=-h_{11}/(2\det\mathrm{Hess})\ne0$. The curve $\Gamma_p=\{\lambda=0\}$, and by (G4)(b) $\Gamma_{\mathrm{bit}}\subset\Bd_p$ is transversal to it, so $\lambda$ has a simple zero along $\Gamma_{\mathrm{bit}}$ and $F|_{\Gamma_{\mathrm{bit}}}$ vanishes to order exactly $2$.
\end{proof}

\begin{prop}[Number of planes of type (o)]\label{prop:o}
$\#(\mathrm o)=12\cdot96-2\cdot108=936$.
\end{prop}
\begin{proof}
In $\mathbb P^{3\vee}$, the surface $\Y$ (degree $12$, (F2)) and the curve $\Gamma_{\mathrm{bit}}$ (degree $96$, Proposition~\ref{prop:plucker}) have intersection number $12\cdot96=1152$. By (G2), the points of $\Y\cap\Gamma_{\mathrm{bit}}$ are the planes tangent to $Y$ at a point $z$ and bitangent to $B$ (total cost $3$). In particular $C'$ is nodal and irreducible there: if $C'$ were cuspidal, or had two singular points, the cost would be $\ge 4$. Hence these planes are smooth points of $\Y$, which is singular only along the dual of the parabolic curve (cuspidal edge) and along the $27$ lines of planes through a line of $Y$ (double lines), and the intersection numbers can be computed there. Moreover: if $z\notin B$, $H$ is of type (o); if $z\in B$, $H=T_zY$ is tangent to $B$ at $z$ and at a second point, i.e.\ of type (p). By (G4)(a) the multiplicity is $1$ at planes of type (o), and by Proposition~\ref{prop:mult} it is $2$ at planes of type (p). With $\#(\mathrm p)=108$ (Proposition~\ref{prop:108}), $1152=\#(\mathrm o)+2\cdot108$, so $\#(\mathrm o)=936$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

By (M1), $\supp:P\to\mathbb P^{3\vee}$ is proper, so $\chi(\mathcal P)=\int_{\mathbb P^{3\vee}}\chi(\Pbar_H)\,d\chi(H)$ (Euler characteristic of a constructible fibration). For smooth $C_H$ the fibre is an abelian threefold, with $\chi=0$. For $H$ with $a_H>0$ and $C_H$ singular, $\chi(\Pbar_H)=0$ by Proposition~\ref{prop:vanish}. By Proposition~\ref{prop:classif}, the remaining planes are those of types (k), (n), (o), (s), finite in number, with $\chi(\Pbar_H)=2,1,1,1$ by Propositions~\ref{prop:k}, \ref{prop:n}, \ref{prop:oweight}, \ref{prop:s}, and with numbers $120,378,936,45$ by Propositions~\ref{prop:easy} and \ref{prop:o}. Hence
\[
\chi(\mathcal P)=120\cdot2+378\cdot1+936\cdot1+45\cdot1=240+378+936+45=1599.\qquad\blacksquare
\]

\section{Remarks}

\begin{rem}[Misprints in \cite{M}]
(a) In the computation of case (o) the intersection numbers with the diagonal are printed as $0$; they must be $\Delta\cdot f_i=1$ (Proposition~\ref{prop:108}). (b) In case (n) the sentence ``$C$ has four simple nodes'' should read five (four meeting points of $C_1,C_2$ and the node of $C_2$), which matches $\overline P=\mathbb P^5$ there. (c) In case (n) the labels $\nu_*(\mathcal O(d-1)\oplus\mathcal O(-d))$ omit a twist: their degrees add up to $-1$, not to $-5$. (d) Definition~2.1 defines the Prym as $\mathrm{Fix}^0(-\tau^*)$; for \'etale covers (case (k)) the correct object is $\ker\Nm$ (Proposition~\ref{prop:k}, Step~1).
\end{rem}

\begin{rem}[The case $d=2$]
In the four-dimensional example of \cite{MT} (K3 double cover of a del Pezzo surface of degree $2$) the analogue of case (k) has weight $2$, in agreement with the value $212$ of Remark~5.5 of \cite{M} and with Menet's computation \cite{Me}.
\end{rem}

\begin{rem}[Local structure]
The local structure of $\overline J(C)$ at a sheaf that is not locally free at any node is given by Casalaina-Martin--Kass--Viviani \cite{CKV}, Theorem~A(i) (Section~7.1 for integral nodal curves): $\widehat{\mathcal O}\cong k[[X_i,Y_i,W_j]]/(X_iY_i)$, with the node-wise input of \cite{K} that $k[[u,v]]/(uv)$ is a miniversal deformation ring of the local module. Smoothness of the relative compactified Jacobian over a smooth base is in \cite{FGvS}. This agrees with the picture used in Proposition~\ref{prop:k}.
\end{rem}

\end{document}